\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=28mm,top=26mm,bottom=26mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,tikz}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,69,97}
\definecolor{rust}{RGB}{162,64,25}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={A tight 3/2 bound for half-integral solutions of the T-tour relaxation},
  pdfauthor={Wei Xie},pdfsubject={Combinatorial optimization}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\odd}{\operatorname{odd}}
\newcommand{\EE}{\mathbb E}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\Ncal}{\mathcal N}
\newcommand{\Dcal}{\mathcal D}

\newcommand{\ch}{\chi}
\newcommand{\LP}{\operatorname{LP}}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\ddoi}[1]{\href{https://doi.org/#1}{\textup{doi:}\nolinkurl{#1}}}
\newcommand{\eqtitle}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\title{\vspace{-1.4em}\bfseries A tight \(3/2\) bound for half-integral solutions\\
of the \(T\)-tour relaxation}
\author{Wei Xie\\[2pt]\small\href{mailto:xiew7739@outlook.com}{\texttt{xiew7739@outlook.com}}}
\date{}
\begin{document}
\maketitle
\vspace{-1.9em}
\begin{abstract}
A \(T\)-tour is a connected spanning multiset of
edges whose odd-degree vertices form a given set \(T\) of even cardinality.
We prove that the standard partition and cut relaxation for minimum-cost
\(T\)-tours has integrality gap \(3/2\) on instances admitting a
half-integral optimum. The bound is tight for each fixed positive even
number of terminals. More precisely, every half-integral feasible point
\(x\) admits a distribution on \(T\)-tours in which edge \(e\) is used at
most \(3x_e/2\) times in expectation. Given \(x\) and nonnegative rational
costs \(c\), we find a tour of cost at most \(3c^\top x/2\) in deterministic
polynomial time. The proof coordinates deletions in two spanning trees.
Distinct representatives ensure that when a correction edge bypasses a
deleted tree edge, the rest of the detour is present.
A fractional assignment extends this proof to certain distributions
of tree pairs and yields the same bound for a family of quarter-integral
extreme points. A seven-vertex example separates the existence of such
tree pairs from the existence of the desired tour distribution.
\end{abstract}

\section{Introduction}\label{sec:intro}

The edge multiset of a closed spanning walk gives every vertex even
degree. In an open spanning walk, precisely the two endpoints
have odd degree.
The minimum-cost connected \(T\)-join problem extends both settings
by allowing any prescribed set \(T\) of odd-degree vertices.
A natural algorithm first chooses a cheap spanning tree and then adds
edges to correct the degree parities. In the cases of interest here, the correction can cost too much.
We show how to remove edges from the tree and use the correction
itself to reconnect the resulting forest.

We use the term \emph{\(T\)-tour} for a connected spanning \(T\)-join.
Let
\(G=(V,E)\) be a finite connected undirected loopless multigraph with
nonnegative edge costs \(c\). Fix \(T\subseteq V\) of even cardinality
and call its members \emph{terminals}. For an edge multiset \(H\) let
\(\ch^H\) be its multiplicity vector, \(\odd(H)\) its set of odd-degree
vertices and \(c(H)=c^\top\ch^H\). A \emph{\(T\)-join} satisfies
\(\odd(H)=T\). The objective is to find such a multiset of minimum cost subject
to the additional requirement that \((V,H)\) be connected.

\subsection{The relaxation and the result}

Write \(x(A)=\sum_{e\in A} x_e\) for \(A\subseteq E\). For any nonempty
proper subset \(U\) of \(V\), let \(\delta(U)\) be the cut with shores
\(U\) and \(V\setminus U\). We identify complementary shores and call a
cut \(T\)-even or \(T\)-odd according to the parity of \(|U\cap T|\).
For a partition \(\Pcal\) of \(V\), let \(\delta(\Pcal)\) consist of
the edges joining distinct parts. The standard relaxation for connected
\(T\)-joins \cite{cfg,sebo,traub} minimizes \(c^\top x\) over the
polyhedron \(P_T(G)\) defined by
\begin{equation}\label{eq:lp}
\begin{aligned}
 x(\delta(\Pcal))&\ge |\Pcal|-1
   &&\text{for every partition }\Pcal\text{ of }V,\\
 x(\delta(U))&\ge 2
   &&\text{for every }T\text{-even cut }\delta(U),\\
 x_e&\ge 0 &&\text{for every }e\in E.
\end{aligned}
\end{equation}
Contracting the parts of a partition preserves connectivity, giving
the first inequality. In a \(T\)-tour, summing degrees on one shore
of a \(T\)-even cut shows that its positive crossing count is even.
Every cut has value at least one by the two-part partition inequality.

Let \(\LP\) denote the optimum of this relaxation and let \(\OPT\)
denote the minimum cost of a \(T\)-tour. We call \(x\) \emph{half-integral}
if \(2x\in\ZZ^E\). The entries of \(x\) may exceed one.

\begin{theorem}\label{thm:main}
Let \(T\) be any set of even cardinality. For every half-integral
\(x\in P_T(G)\), there is a finite distribution on \(T\)-tours \(W\)
such that
\begin{equation}\label{eq:main}
                 \EE[\ch^W_e]\le \tfrac32 x_e
                 \qquad\text{for every }e\in E.
\end{equation}
Given \(x\) and nonnegative rational costs \(c\), one can find a
\(T\)-tour of cost at most \(3c^\top x/2\) in deterministic polynomial time.
\end{theorem}

The same distribution works for all nonnegative cost vectors. For
example, an edge with \(x_e=1/2\) may occur twice in an individual tour,
provided its average multiplicity is at most \(3/4\). Multiplying
\eqref{eq:main} by the edge costs and summing gives
\[
             \OPT \le \EE[c(W)] \le \tfrac32 c^\top x .
\]
This inequality compares the tour with the \emph{given} point \(x\).
If the relaxation has a half-integral optimum, we may take that point
and obtain \(\OPT\le 3\LP/2\). Finding such an optimum is a separate
problem. In Proposition~\ref{prop:sharp} we show that the supremum of
\(\OPT/\LP\), for \(\LP>0\), is exactly \(3/2\) on this class even
when \(|T|\) is fixed at any positive even number.

\subsection{Where the difficulty arises}

Suppose that a tree \(S\) has already been chosen. The remaining parity
requirement is \(Q=T\triangle\odd(S)\), where \(\triangle\) denotes
symmetric difference. Adding a \(Q\)-join to \(S\) gives a \(T\)-tour.
By the description of the spanning-tree polytope~\cite{schrijver},
the partition inequalities give a distribution on trees of expected
cost at most \(c^\top x\). To obtain a factor of \(3/2\), a natural next step
is to use \(x/2\) to pay for a \(Q\)-join. Every \(Q\)-odd cut must
carry at least one unit of this vector. A cut \(C\) with \(x(C)<2\),
called a \emph{narrow cut}, can prevent this.

For half-integral \(x\), the only narrow cut values are \(1\) and
\(3/2\). Consider a cut of value \(3/2\) that \(S\) crosses twice.
It is \(T\)-odd, hence also \(Q\)-odd. The putative correction vector
supplies only \(3/4\) on this cut. Selecting a tree that crosses every
narrow cut once would avoid the deficit. Even on four vertices this
can be impossible. In \(K_4\), take every vertex as a terminal and set
each edge value to \(1/2\). All four singleton cuts are narrow, but a
spanning tree cannot have four leaves. Section~\ref{sec:example}
works out the rounding for this point.

\subsection{Relation to earlier work}

Cheriyan, Friggstad and Gao~\cite{cfg} obtained a \(13/8\) guarantee
for minimum-cost connected \(T\)-joins. Seb\H{o}~\cite{sebo} reduced
the factor to \(8/5\), and Traub~\cite{traub} proved an \(11/7\) bound
for \eqref{eq:lp}. These bounds allow arbitrary nonnegative costs and
arbitrary fractional optima. With unit costs, Seb\H{o} and
Vygen~\cite{sv} obtained a \(3/2\) guarantee for connected \(T\)-joins
by an ear-decomposition argument. Theorem~\ref{thm:main} allows the
cost to vary from edge to edge and restricts the point being rounded.

The path problem has two features that matter here. First, in the
metric path Held--Karp relaxation the endpoints have degree one and
the remaining vertices have degree two. Thus if \(x\) is half-integral,
the identity
\[
 x(\delta(U))=\sum_{v\in U}x(\delta(\{v\}))-2x(E(U))
\]
forces every cut value to be integral, where \(E(U)\) is the set of
edges with both ends in \(U\). This is the key simplification in
Gao's half-integral path result~\cite{gao}. It rules out the deficit
of \(1/4\) just described. The partition inequalities in \eqref{eq:lp}
allow fractional degrees.

Second, the narrow cuts separating two prescribed endpoints form a
chain when oriented towards one endpoint. Gottschalk and
Vygen~\cite{gv} used this order to arrange a decomposition into
spanning trees with simultaneous single crossings on sets of narrow
cuts. With more terminals, the shores can branch. Gottschalk
\cite[Fig.~2.8]{gottschalk} gives a half-integral extreme point with
four terminals whose support contains no tree crossing every narrow
cut once. The four-vertex example above exhibits the same difficulty
without the extremality requirement.

Our starting point is the deletion of lonely edges introduced for the
path problem by Seb\H{o} and van Zuylen~\cite{svz} and developed for
\(T\)-tours by Traub~\cite{traub}. An edge is lonely if its tree
crosses some narrow cut only at that edge. Deleting it saves its
cost, at the risk of leaving several components after parity
correction. A correction edge can itself connect some of these
components. In recent work on the metric path Held--Karp relaxation,
Li~\cite{li} proves the \(3/2\) bound for unrestricted fractional
points using a strengthened cycle decomposition to control this
saving.

\subsection{How two trees share the cost}

We coordinate the deletions before computing either correction.
Replace edge \(e\) by \(2x_e\) copies and pack two disjoint spanning
trees. There are at most three copies on a narrow cut. If the two
trees use three of them, one tree crosses once and the other crosses
twice. We arrange for exactly one of the three copies to be deleted.
A deletion on the double side eliminates the deficit. A deletion on
the single side creates a deficit in \emph{both} rounds, but also
frees one full unit of the deleted edge.

The division of this unit explains the constant in
Theorem~\ref{thm:main}. We spend \(1/4\) on each of the two parity
corrections. The remaining \(1/2\) pays for adding the deleted edge
back twice with probability at most \(1/4\). The central issue is
that one correction edge can cross many deleted cuts. We assign a
distinct representative to each such cut. A representative may bypass
its own deletion, while its use restores every other deleted edge
needed for the bypass. This gives a pathwise proof of connectivity
and an expectation bound for each edge separately.

Section~\ref{sec:delete} proves the simultaneous deletion rule.
Section~\ref{sec:half} establishes the edge bounds, and
Section~\ref{sec:alg} gives the deterministic algorithm and the
sharp examples. Section~\ref{sec:pair} replaces distinct
representatives by a fractional assignment. Section~\ref{sec:examples}
shows both the additional points covered by this assignment and the
limitations of the tree-pair hypothesis.

\section{Parity correction on four vertices}\label{sec:example}

We first describe the two facts about parity correction that the
proof uses. We then carry out both rounds on a graph small enough to
list the entire distribution. In the example a single correction edge
can be responsible for restoring two different deletions.

\subsection{Correction after deletion}

For edge multisets use \(\uplus\) to denote addition of multiplicities.
If \(F\) is a forest and \(Q=T\triangle\odd(F)\), then \(|Q|\) is even.
For every cut \(C=\delta(U)\), summing degrees in \(U\) gives
\begin{equation}\label{eq:parity}
        |U\cap Q|\equiv |U\cap T|+|C\cap F|\pmod 2 .
\end{equation}
The odd-degree set of \(F\uplus J\) is \(T\) for every \(Q\)-join
\(J\). Whether the union is connected depends on the choice of \(J\).

The \(Q\)-join theorem of Edmonds and Johnson~\cite{ej,schrijver}
says that a nonnegative vector \(y\) dominates a convex combination
of \(Q\)-joins if and only if \(y(C)\ge1\) for every \(Q\)-odd cut \(C\).
Equivalently, we can choose a random \(Q\)-join \(J\) with
\(\EE[\ch^J_e]\le y_e\) on every edge. We may take each join to be
an edge set, since removing two copies of an edge preserves parity.
When \(y(C)=1\) on a \(Q\)-odd cut, every join of positive probability
crosses it exactly once. Indeed, the number of crossings is at least
one and has expectation at most one.

\subsection{Two rounds on the complete graph with four vertices}

Let \(V=T=\{0,1,2,3\}\) and write \(ij\) for the edge joining \(i\)
and \(j\). Set \(x_e=1/2\) on the six edges of \(K_4\). The two paths
\[
             S_0=0\text{--}1\text{--}2\text{--}3 ,
       \qquad S_1=2\text{--}0\text{--}3\text{--}1
\]
partition the edges. Their average is \(x\), proving all partition
inequalities. Each two-vertex shore gives a cut of value two, so
the \(T\)-even cut constraints also hold. The four singleton cuts
have value \(3/2\).

At vertices \(1\) and \(2\) the first tree has degree two, and at
vertices \(0\) and \(3\) the second tree has degree two. The vector
\(x/2\) therefore fails as a parity correction for each tree. Delete
\(01\) and \(23\) from \(S_0\), leaving \(F_0=\{12\}\), and keep
\(F_1=S_1\). Each singleton cut loses exactly one crossing across
the two trees. The degrees at \(1\) and \(2\) are now one in each
forest. At \(0\) and \(3\) they are zero in \(F_0\) and two in
\(F_1\). Thus both forests require a \(\{0,3\}\)-join.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[
  vertex/.style={circle,draw=ink,fill=white,text=ink,minimum size=5.7mm,inner sep=0pt,font=\small},
  treeedge/.style={draw=ink,line width=1.15pt},
  lost/.style={draw=black!55,dash pattern=on 3pt off 2pt,line width=.85pt},
  added/.style={draw=rust,line width=1.05pt},
  every node/.style={font=\small}]
\foreach \k in {0,1,2,3}{
 \begin{scope}[xshift=\k*3.88cm]
  \coordinate (a) at (0,1.48);
  \coordinate (b) at (2,1.48);
  \coordinate (c) at (2,0);
  \coordinate (d) at (0,0);
  \ifnum\k=0
    \draw[treeedge] (a)--(b)--(c)--(d);
    \node at (1,-.67) {\(S_0\)};
  \fi
  \ifnum\k=1
    \draw[treeedge] (c)--(a)--(d)--(b);
    \node at (1,-.67) {\(S_1=F_1\)};
  \fi
  \ifnum\k=2
    \draw[treeedge] (b)--(c);
    \draw[lost] (a)--(b) (d)--(c);
    \draw[added] (a)--(d);
    \node at (1,-.67) {\(F_0\uplus\{03\}\)};
  \fi
  \ifnum\k=3
    \draw[treeedge] (b)--(c);
    \draw[added] (a)--(d);
    \draw[added] (a) to[bend left=12] (b) (a) to[bend right=12] (b);
    \draw[added] (c) to[bend left=12] (d) (c) to[bend right=12] (d);
    \node at (1,-.67) {\(W_0\)};
  \fi
  \foreach \pt/\id in {a/0,b/1,c/2,d/3} \node[vertex] at (\pt) {\(\id\)};
 \end{scope}
}
\end{tikzpicture}
\caption{Two trees and one outcome of the first round. In the third
panel the dashed edges have been deleted. Adding \(03\) gives the
required degrees modulo two, but leaves two components. The last
panel shows the two doubled edges prescribed by the restoration rule.}
\label{fig:four}
\end{figure}

Give the deleted edges \(01,23\) capacity \(1/2\) each and the other
four edges capacity \(1/4\) each. The following four paths, each
chosen with probability \(1/4\), use exactly these capacities in
expectation. The middle column records the first round before
reconnection.
\[
\begin{array}{@{}lcl@{}}
\toprule
 J & \text{Components of }F_0\uplus J & \text{Edges added in pairs}\\
\midrule
 0\text{--}3                      & 2 & 01,\ 23\\
 0\text{--}1\text{--}3            & 1 & \text{none}\\
 0\text{--}2\text{--}3            & 1 & \text{none}\\
 0\text{--}1\text{--}2\text{--}3  & 1 & \text{none}\\
\bottomrule
\end{array}
\]
The second round is always connected because \(F_1\) is a tree.
In the first round, reserve \(02\) as a substitute for \(01\) and
\(13\) as a substitute for \(23\). The remaining edge \(03\) crosses
both singleton cuts at \(0\) and \(3\). When the join uses \(03\), we
restore two copies of each deleted edge, as in Figure~\ref{fig:four}.
One doubled edge would suffice in this particular outcome. Keeping
both makes the rule independent of the order in which we examine the
cuts.

Choose a round with equal probability, then a path uniformly. The
expected multiplicity of \(01\) is
\[
 \underbrace{0}_{\text{forest}}
   +\underbrace{\tfrac12}_{\text{join}}
   +\underbrace{\tfrac12\cdot\tfrac14\cdot 2}_{\text{restoration}}
 =\tfrac34 .
\]
The same calculation holds for \(23\). Each other edge belongs to
one forest and has join probability \(1/4\) in either round. Its
expected multiplicity is \(1/2+1/4=3/4\). All six bounds in
\eqref{eq:main} hold with equality for this distribution. The
example illustrates the accounting. For unit costs a star is already a tour of cost three, while
this distribution has expected cost \(9/2\).

\section{Choosing the deletions jointly}\label{sec:delete}

A deletion chosen for one cut can remove the deficit at another.
A second deletion there might then undo the first improvement. To
control these interactions we use only the crossing counts of two
trees on narrow cuts. We can therefore work with an arbitrary point \(x\in P_T(G)\).

Let \(\Ncal(x)=\{C:x(C)<2\}\) be the set of narrow cuts.
A pair of spanning trees \((S_0,S_1)\) is \emph{admissible for \(x\)}
if
\begin{equation}\label{eq:admiss}
          |S_0\cap C|+|S_1\cap C|\le3
                        \qquad(C\in\Ncal(x)).
\end{equation}
The trees may share an edge. We distinguish the two occurrences
of a shared edge when counting crossings or deleting it from one
of the trees. Each tree must cross every cut at least once. Thus
the \emph{profile} \((|S_0\cap C|,|S_1\cap C|)\) of a narrow cut
is one of \((1,1),(1,2),(2,1)\).

Call a narrow cut \emph{active} if the two trees cross it three times
in total. For an active cut \(C\), let \(i(C)\) be the index of the
tree crossing \(C\) once and let \(a_C\) be its single crossing edge.
Deleting \(a_C\) from this tree changes the profile at \(C\) to
\((0,2)\) or \((2,0)\). The same deletion can also change a different
cut from \((1,2)\) or \((2,1)\) to \((1,1)\). The next lemma makes
these effects compatible across all the cuts.

\begin{lemma}[Simultaneous deletion]\label{lem:delete}
For every admissible pair there is a set \(\Dcal\) of active cuts
with the following property. Delete \(a_C\) from \(S_{i(C)}\) for
every \(C\in\Dcal\), obtaining forests \(F_0,F_1\). Every narrow
cut outside \(\Dcal\) has profile \((1,1)\) in the forests. Each cut
in \(\Dcal\) has profile \((0,2)\) or \((2,0)\) and contains exactly
one deleted occurrence, its own.
\end{lemma}

\begin{proof}
If a tree \(S\) crosses \(C\) only at \(a\), the two components of
\(S-a\) are the two shores of \(C\). We call \(C\) the fundamental
cut of \(a\) in \(S\). In particular, the same edge of \(S\) cannot
be the unique crossing of two different cuts.

\eqtitle{The effect of one deletion}
Form a directed graph on the active cuts. Draw an arc \(C\to B\)
if \(C\ne B\) and \(a_C\in B\). The arc records that deleting the
single crossing of \(C\) removes a crossing of \(B\) as well.
In \(S_{i(C)}\) the cut \(B\) must have two crossings, by uniqueness
of the fundamental cut. Thus arcs go between the two classes
\(A_j=\{C:i(C)=j\}\), \(j=0,1\). The same reasoning shows that no
candidate deletion crosses a narrow cut of profile \((1,1)\).

\eqtitle{At most one incoming arc}
Fix a tree \(S\). The edges of \(S\) whose fundamental cuts are
\(T\)-odd form a \(T\)-join \(I_S\). To see this, root the tree
and select the parent edge of a nonroot vertex if its subtree has
an odd number of terminals. At each nonroot vertex, the number of
terminals in its subtree equals its own terminal indicator plus the
sum of the terminal counts in its child subtrees. Reducing modulo
two gives the required degree parity. At the
root the same identity uses the evenness of \(|T|\).

Now consider an active cut \(B\) and the tree \(S\) crossing it twice.
The cut is \(T\)-odd, so exactly one of its two crossings belongs to
\(I_S\). Every deletion that could give an arc into \(B\) is an edge
of \(I_S\), because its fundamental cut is narrow and hence \(T\)-odd.
There is only one possible edge, and that edge determines its
fundamental cut. This proves the in-degree bound.

\eqtitle{Selecting the cuts}
We need a set with no internal arc and an arc from the set to each
vertex outside it. Write \(N^+(X)\) for the out-neighbors of \(X\).
If \(X\subseteq A_0\) has been chosen, the vertices in \(A_1\) that
receive no arc from \(X\) must all be chosen. The same condition in
the other direction gives the two equations
\[
       Y=A_1\setminus N^+(X),\qquad X=A_0\setminus N^+(Y).
\]
Starting with \(X=\varnothing\), successively update \(Y\) and then
\(X\) by these equations. The composite map on \(X\) is monotone,
since each update reverses inclusion. The iterates of \(X\) therefore
increase and stabilize after at most \(|A_0|\) strict increases.

At a fixed point \(\Dcal=X\cup Y\) has the required arc properties.
Every unselected active cut loses exactly one crossing on its double
side, by the in-degree bound. A selected cut loses only its own
single crossing. The cuts of profile \((1,1)\) are unchanged.
\end{proof}

Write
\[
 \Dcal_i=\{C\in\Dcal:i(C)=i\},\qquad
 D_i=\{a_C:C\in\Dcal_i\},\qquad F_i=S_i\setminus D_i.
\]
The edges \(a_C\) for \(C\in\Dcal\) are distinct even in the original
graph. Two selected deletions of the same edge at different cuts
would create an arc between them. More generally, every edge in
\(D_0\cup D_1\) crosses only its own cut among the selected cuts.

For \(i=0,1\), let \(Q_i=T\triangle\odd(F_i)\). All narrow cuts
are \(T\)-odd. By \eqref{eq:parity} a narrow cut is \(Q_i\)-odd
precisely when \(F_i\) crosses it evenly. Lemma~\ref{lem:delete}
therefore gives the same set of narrow cuts requiring correction
in both rounds,
\begin{equation}\label{eq:selected}
       \{C\in\Ncal(x):C\text{ is }Q_i\text{-odd}\}=\Dcal
                       \qquad(i=0,1).
\end{equation}
For instance, in Section~\ref{sec:example} the four singleton cuts
form the directed cycle \(0\to1\to3\to2\to0\). The iteration
above selects \(1,2\). Interchanging the roles of the classes selects
\(0,3\), giving the deletions in Figure~\ref{fig:four}. In
either case the two forests can use a common correction vector.

\section{Rounding a half-integral point}\label{sec:half}

Throughout this section \(x\in P_T(G)\) is half-integral. We first
obtain two trees to which Lemma~\ref{lem:delete} applies. We then
choose, for each deleted tree edge, one crossing that can take its
place without any further charge to that edge.

\subsection{Packing two trees and paying for parity}

Replace each \(e\in E\) by \(2x_e\) labeled copies, obtaining the
multigraph \(M=(V,\widehat E)\). An edge with \(x_e=0\) has no copy.
Every partition into \(p\) parts has at least \(2(p-1)\) crossing
copies by \eqref{eq:lp}. The Nash-Williams--Tutte tree-packing
theorem~\cite{nw,tutte} gives two edge-disjoint spanning trees
\(S_0,S_1\) of \(M\). The vector with value \(1/2\) on each copy has
the same cut and partition values as \(x\). In particular, a narrow
cut contains two or three copies. The trees are disjoint, so their
pair is admissible. Apply Lemma~\ref{lem:delete} in \(M\). All edge
labels in this section refer to copies until we project back to \(G\).

We give both rounds the correction vector
\begin{equation}\label{eq:copybudget}
 y_f=\begin{cases}
       1/2 & \text{if } f\in D_0\cup D_1,\\
       1/4 & \text{otherwise}.
     \end{cases}
\end{equation}
The baseline \(1/4\) on every copy corresponds to \(x/2\) on the
original edges. Every non-narrow cut has at least four copies and
already receives one unit. A selected cut contains exactly three
copies, since the two trees use three different crossings there.
Exactly one is deleted. The increase on that copy brings the total
to \(1/2+1/4+1/4=1\). By \eqref{eq:selected}, these are all the
cuts on which we need to check the join inequalities.

For each \(i=0,1\), the join theorem now supplies a random \(Q_i\)-join
\(J_i\) satisfying
\begin{equation}\label{eq:join}
       \EE[\ch^{J_i}]\le y,\qquad \odd(F_i\uplus J_i)=T .
\end{equation}
Every selected cut is crossed exactly once by each join of positive
probability. We use only the two marginal distributions.

\subsection{Assigning a distinct substitute to each deletion}

Fix a round \(i\). A cut \(C\in\Dcal_i\) has three copies. The deleted
copy \(a_C\) lies in \(S_i\), and the other two are in \(S_{1-i}\).
If the join uses \(a_C\), its endpoints are connected immediately.
Either of the other two copies can in principle bypass \(a_C\) along
a fundamental cycle. But if that cycle contains a second deletion,
the proposed bypass may itself be broken. We allow each candidate
to bypass at most one deletion. On every other selected cut it crosses
in this round, we will use it to trigger a restoration.

\begin{lemma}[Distinct representatives]\label{lem:rep}
For every \(C\in\Dcal_i\) one can choose \(r_C\in S_{1-i}\cap C\)
so that all the chosen copies are distinct.
\end{lemma}

\begin{proof}
Form an auxiliary multigraph \(K\) whose vertices are the edges of
\(S_{1-i}\). For every \(C\in\Dcal_i\), join the two candidates in
\(S_{1-i}\cap C\) by an auxiliary edge labeled \(C\).
We claim that each auxiliary edge is a bridge.

Fix \(C\) and take the path \(P_C\) in \(S_{1-i}\) joining the
endpoints of \(a_C\). This path crosses \(C\) oddly, so it uses
exactly one of the two candidates for \(C\). For a different
\(B\in\Dcal_i\), the only edge of \(S_i\) crossing \(B\) is
\(a_B\ne a_C\). The endpoints of \(a_C\) are on the same shore
of \(B\). Consequently \(P_C\) uses both candidates for \(B\) or
neither of them.

View the edges of \(P_C\) as a subset of the vertices of \(K\).
The cut of \(K\) at this subset consists of just the auxiliary edge
labeled \(C\), proving the claim. Hence \(K\) is a forest. Root
each component and assign every auxiliary edge its child endpoint.
These endpoints are distinct and give the desired \(r_C\).
\end{proof}

There is also a counting proof that will be useful for fractional
points. Removing any \(k\) of the designated edges from \(S_i\)
creates \(k+1\) components. At least \(k\) edges of \(S_{1-i}\)
join different components, and each one crosses at least one of
the \(k\) fundamental cuts. This is Hall's condition. The forest
proof above also gives the representatives by a single traversal
once the auxiliary graph has been built.

\subsection{Reconnecting the forest}

Let \(g_C\) be the other member of \(S_{1-i}\cap C\), so the three
copies of \(C\) are \(a_C,r_C,g_C\). Both candidates survive the
deletions, and \(y_{g_C}=1/4\). If the join uses \(g_C\), add two
copies of \(a_C\). In symbols, the outcome of the round is
\begin{equation}\label{eq:restore}
    W_i=F_i\uplus J_i\uplus
         \biguplus_{\substack{C\in\Dcal_i\\g_C\in J_i}}
                    \{a_C,a_C\}.
\end{equation}
A single copy can be \(g_C\) for several cuts. It can also be the
representative of a different cut. The rule applies to all of its
roles at once.

\begin{lemma}[Reconnection]\label{lem:connected}
For every \(Q_i\)-join \(J_i\) that is an edge set, \(W_i\) is a
\(T\)-tour.
\end{lemma}
\begin{proof}
Adding edges in pairs preserves the odd-degree set in \eqref{eq:join}.
To prove connectivity it suffices to connect the endpoints of every
deleted edge of \(S_i\).

Fix \(a_C\). If \(J_i\) uses \(a_C\) or \(g_C\), then \(W_i\)
contains \(a_C\). Otherwise \(J_i\) must contain \(r_C\), because
\(C\) is \(Q_i\)-odd and has no other crossing copies. The unique
cycle of \(S_i+r_C\) contains \(a_C\), since \(r_C\) crosses its
fundamental cut.

Every other deleted edge \(a_B\) on this cycle has a fundamental
cut \(B\) crossed by \(r_C\). Hence \(r_C\) is one of \(r_B,g_B\).
Distinctness in Lemma~\ref{lem:rep} excludes \(r_B\). It follows
that \(r_C=g_B\), so the very same occurrence of \(r_C\) has restored
\(a_B\) by \eqref{eq:restore}. All edges of the cycle other than
\(a_C\) are therefore present in \(W_i\). They connect the endpoints
of \(a_C\).
\end{proof}

The proof uses a path whose edges are already present. It requires
no recursive assumption that some other missing edge can eventually
be bypassed. This distinction matters when one join edge crosses
many of the fundamental cuts.

\subsection{The expected multiplicity of a copy}

Choose \(i\) uniformly from \(\{0,1\}\) and return \(W_i\). To make
the averaging transparent, first add the expected multiplicities
in the two rounds. Disjointness of the trees gives the following
three possibilities for a copy \(f\).
\[
\begin{array}{@{}lcccc@{}}
\toprule
 \text{Position of }f & \text{Forests} & \text{Joins} &
       \text{Restoration} & \text{Total at most}\\
\midrule
 f\notin S_0\cup S_1      &0&1/4+1/4&0&1/2\\
 f\in F_0\cup F_1         &1&1/4+1/4&0&3/2\\
 f=a_C\text{ for }C\in\Dcal &0&1/2+1/2&2\cdot(1/4)&3/2\\
\bottomrule
\end{array}
\]
In the last row only round \(i(C)\) can restore \(f\).
The probability of restoration is at most \(y_{g_C}=1/4\) in
that round. Even if the same \(g_C\) triggers several restorations,
each restored copy has its own row of this calculation.

Let \(m_e\) count the copies of the original edge \(e\) used by the
two packed trees together. Projecting onto the original labels
preserves connectivity and degrees. After division by two, each of
the \(m_e\) packed copies contributes at most \(3/4\) in expectation,
and each of the remaining copies contributes at most \(1/4\). Thus
\begin{equation}\label{eq:extra}
 \EE[\ch^W_e]\le \tfrac34 m_e+\tfrac14(2x_e-m_e)
        =\tfrac12(x_e+m_e)\le\tfrac32x_e .
\end{equation}
This proves the distributional assertion of Theorem~\ref{thm:main}.
Keeping \(m_e\) in the bound also explains why the choice of a
packing can matter when costs are given.

\section{A deterministic algorithm and tight examples}\label{sec:alg}

\subsection{Pricing the restorations}

The distribution in the proof can have many joins. For a given
cost vector, two minimum-cost join computations suffice. The key is
to charge every restoration to the edge that causes it.

Write \(\widehat c_f=c_e\) for a copy \(f\) of \(e\). For \(i=0,1\),
give each copy the modified cost
\begin{equation}\label{eq:price}
 c'_i(f)=\widehat c_f+
         2\sum_{\substack{C\in\Dcal_i\\g_C=f}}\widehat c_{a_C}.
\end{equation}
For example, in the first round of Figure~\ref{fig:four}, the cost
of \(03\) becomes \(c_{03}+2c_{01}+2c_{23}\). The connection between
the modified objective and the tour is exact. For every edge-set
\(Q_i\)-join \(J\),
\[
  \widehat c(F_i\uplus J)
        +2\sum_{\substack{C\in\Dcal_i\\g_C\in J}}\widehat c_{a_C}
    =\widehat c(F_i)+(c'_i)^\top\ch^J .
\]

For a numerical illustration, keep the trees and deletions of
Figure~\ref{fig:four} and take
\[
 (c_{01},c_{02},c_{03},c_{12},c_{13},c_{23})=(2,3,4,1,3,4).
\]
Under the original costs the least expensive correction in the
first round is \(03\). With the two prescribed restorations it
produces a tour of cost \(1+4+2(2+4)=17\). After repricing, the
edge \(03\) costs \(16\) and the shortest \(0\)-to-\(3\) path is
\(0\text{--}1\text{--}3\), of cost five. Adding it to \(F_0\)
produces a tour of cost six, without restoration. The second round
keeps \(S_1\) and adds \(03\), for a total cost of \(14\). Here
\(c^\top x=17/2\), so the target is \(51/4\). With the prescribed
restorations, minimizing the original join costs would give two
tours above the target. Repricing brings the first below it.

\begin{center}
\begin{minipage}{.965\linewidth}
\hrule\smallskip
\textbf{Algorithm 1. Rounding a half-integral point for given costs}\\[2pt]
\emph{Input.} A connected graph \(G\), a terminal set \(T\) of even size,
a half-integral \(x\in P_T(G)\) and nonnegative rational costs \(c\).
\begin{enumerate}
\setlength{\itemsep}{.25em}\setlength{\topsep}{0pt}
\item Make \(\min\{2x_e,4\}\) labeled copies of each edge \(e\).
Pack two disjoint spanning trees \(S_0,S_1\) of minimum total cost.
\item List the narrow fundamental cuts of the two trees. Apply
Lemma~\ref{lem:delete} to compute \(F_0,F_1\) and the selected cuts.
\item For each \(i=0,1\) find representatives by
Lemma~\ref{lem:rep}, form \(Q_i=T\triangle\odd(F_i)\) and compute
the costs \(c'_i\) in \eqref{eq:price}.
\item Find a minimum-cost \(Q_i\)-join under \(c'_i\) for each
\(i\). Use \eqref{eq:restore} to form \(W_i\).
\item Return the cheaper tour under the original costs, projecting
its copies back to \(G\).
\end{enumerate}
\hrule
\end{minipage}
\end{center}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
For now, use the full copy graph. For each \(i\), the minimum of
\((c'_i)^\top\ch^J\) over \(Q_i\)-joins is at most its expectation
under \eqref{eq:join}. We can choose an edge-set minimizer since
\(c'_i\ge0\). Lemma~\ref{lem:connected} applies to any such minimizer.
The cheaper of the resulting tours therefore costs at most the
average cost in \eqref{eq:extra}. Writing \(B(x,c)\) for the minimum
total cost of two disjoint spanning trees in the copy graph gives
the more precise guarantee
\begin{equation}\label{eq:packcost}
         c(W)\le \tfrac12 c^\top x+\tfrac12 B(x,c)
                     \le \tfrac32 c^\top x .
\end{equation}
The last inequality follows from disjointness and nonnegative costs.
In particular, with unit costs the bound is \(|V|-1+x(E)/2\).

We justify the truncation in Step 1. A pair of trees uses at most
two copies of any original edge. Relabeling those copies preserves any
packing, including a minimum-cost one. Such a packing certifies the
partition inequalities for the truncated half-vector. Every cut
affected by truncation retains at least four copies, so the \(T\)-even
cut inequalities hold as well. The narrow cuts and their crossing
copies are unchanged. Applying the preceding argument to this smaller
half-vector gives \eqref{eq:packcost} for the original \(x\).

The truncated graph has at most \(4|E|\) edges. A minimum-weight
independent set of size \(2(|V|-1)\) in the union of two graphic
matroids splits into two spanning trees. Weighted matroid union
finds such a set and its partition in polynomial time
\cite{schrijver}. Every narrow cut is crossed once by at least one
tree, so it appears among their \(2(|V|-1)\) fundamental cuts.
Duplicates can be removed by identifying complementary shores.
The fixed-point computation in Lemma~\ref{lem:delete} and the
forest traversals in Lemma~\ref{lem:rep} take polynomial time.
The modified costs have polynomial encoding length, and minimum-cost
joins can be computed by weighted matching \cite{ej,schrijver}.
\end{proof}

\subsection{Tightness with a fixed number of terminals}

There are two ways to increase the size of a cycle example. We can
add terminals, or we can keep the terminals fixed and lengthen the
paths between them. The second choice separates the effect of the
number of terminals from that of the graph size.

\begin{proposition}\label{prop:sharp}
Fix any integer \(r\ge1\). Among instances with \(|T|=2r\), positive
LP value and a half-integral optimum of \eqref{eq:lp}, the supremum
of \(\OPT/\LP\) is \(3/2\).
\end{proposition}

\begin{proof}
Theorem~\ref{thm:main} gives the upper bound. For the lower bound,
take a unit-cost cycle on \(2rh\) vertices, where \(h\ge2\), and
place a terminal at every \(h\)-th vertex. We call the \(2r\) segments of length \(h\)
between consecutive terminals \emph{arcs}. This construction varies
the cycle examples in \cite{cfg,sv}.

The all-ones vector is feasible. To see that it is optimal, fix an
arc \(A\). Any two different edges \(e,f\) of \(A\) bound a nonempty
interval of nonterminals. Its cut consists of exactly \(e,f\).
Thus \(x_e+x_f\ge2\) for every feasible \(x\). Summing over all
unordered pairs in \(A\) gives
\[
        (h-1)x(A)\ge 2\binom{h}{2}=h(h-1).
\]
Summing over the arcs proves \(\LP=2rh\).

In any \(T\)-tour the two incident edge multiplicities at a
nonterminal have the same parity. At a terminal their parities
differ. Thus parity is constant along each arc and alternates from
one arc to the next. Each of the \(rh\) edges on the odd arcs has
multiplicity at least one. On the even arcs every used edge has
multiplicity at least two, and connectivity allows only one unused
edge on the whole cycle. Consequently \(\OPT\ge rh+2(rh-1)\).

Use multiplicity one on alternate arcs and two on the remaining
arcs, then reduce one multiplicity of two to zero. The support is a
spanning path and the parities are unchanged. We obtain
\[
            \OPT=3rh-2,\qquad
            \frac{\OPT}{\LP}=\frac32-\frac{1}{rh}.
\]
Taking \(h\) to infinity with \(r\) fixed proves the claim.
\end{proof}

For \(h=2\) the edge multiplicities before omitting an edge repeat
as \(1,1,2,2\). This is the alternating-terminal family checked in
Lean. For \(r=2\), letting \(h\) grow instead gives a four-terminal
family with the same limiting ratio. The LP optimum in both cases
is integral. The loss comes from the alternating parities along
the arcs, even when the LP has no fractional coordinates.

\section{A sufficient condition for fractional points}\label{sec:pair}

Half-integrality played two roles in the preceding proof. It furnished
a pair of trees whose combined incidence vector is dominated by \(2x\).
It also ensured that every selected cut had just three crossing copies,
so that choosing one representative left only one other candidate.
We now separate these roles. We allow domination to hold in expectation
over tree pairs. For each fixed pair, we use the partition inequalities
to distribute one unit of replacement capacity over the edges of each
deleted cut.

\begin{theorem}\label{thm:pair}
Let \(x\in P_T(G)\). Suppose there is a distribution on spanning-tree
pairs \((S_0,S_1)\) such that every pair of positive probability satisfies
\eqref{eq:admiss} and
\begin{equation}\label{eq:dom}
                 \EE[\ch^{S_0}+\ch^{S_1}]\le2x .
\end{equation}
Then there is a distribution on \(T\)-tours satisfying \eqref{eq:main}.
\end{theorem}

Admissibility is a condition on \emph{each pair}. An individual
edge may be used more than \(2x_e\) times by some pairs,
provided the average in \eqref{eq:dom} respects its bound. The example
in Section~\ref{sec:examples} needs this distinction.

\subsection{Distributing the cost of reconnection}

Fix an admissible pair and apply Lemma~\ref{lem:delete} on \(G\).
All expectations in this subsection are conditional on the pair.
For \(C\in\Dcal\) write \(d_C=x(C)\), so \(1\le d_C<2\). The shortfall of
\(x/2\) on \(C\) is \((2-d_C)/2\). Put
\begin{equation}\label{eq:raise}
         b=\sum_{C\in\Dcal}(2-d_C)\ch^{\{a_C\}},
              \qquad y=\tfrac12(x+b).
\end{equation}
Only \(a_C\) contributes to \(b(C)\) among the selected deletions.
Hence \(y(C)=1\) for each selected cut. A non-narrow cut receives at
least one unit from \(x/2\) alone. As in \eqref{eq:selected} and
\eqref{eq:join}, both rounds admit random \(Q_i\)-joins with expected
multiplicities bounded by \(y\).

Deleting \(a_C\) saves one occurrence across the two rounds. The
two correction vectors together consume an extra \(2-d_C\) on this
edge. That leaves \(d_C-1\) for restoration. Since a restoration
uses two copies, its expected number must be at most \((d_C-1)/2\).
We meet this requirement by allowing an edge of the join to bypass
one of the deletions on its tree path. The next lemma specifies how
much of this allowance each cut can use.

\begin{lemma}[Fractional representatives]\label{lem:assign}
For each \(i\) there are numbers \(z_{Ce}\ge0\), indexed by
\(C\in\Dcal_i\) and \(e\in C\), satisfying
\begin{equation}\label{eq:flow}
       \sum_{e\in C} z_{Ce}=1\quad(C\in\Dcal_i),\qquad
       \sum_{\substack{C\in\Dcal_i\\e\in C}}z_{Ce}\le x_e
                                     \quad(e\in E).
\end{equation}
\end{lemma}
\begin{proof}
Take any \(\mathcal U\subseteq\Dcal_i\). Removing \(a_C\) for
\(C\in\mathcal U\) from \(S_i\) gives a partition into
\(|\mathcal U|+1\) components. The endpoints of an edge of \(G\)
fall in different components exactly when their path in \(S_i\)
uses at least one removed edge. The crossing edges of this partition
are therefore precisely \(\bigcup_{C\in\mathcal U} C\). By \eqref{eq:lp},
\[
              x\Bigl(\bigcup_{C\in\mathcal U} C\Bigr)
                       \ge|\mathcal U|.
\]

Construct a flow network with one node for each cut in \(\Dcal_i\)
and one for each edge of \(G\). Give the arc from the source to a
cut node capacity one. Connect that node to every edge in the cut
with unlimited capacity. Give the arc from edge \(e\) to the sink
capacity \(x_e\). If the source side contains the cut nodes in
\(\mathcal U\), it must also contain all their neighbors to have
finite capacity. The displayed inequality then bounds the capacity
from below by \(|\Dcal_i\setminus\mathcal U|+|\mathcal U|\).
Max-flow min-cut gives a flow saturating the source arcs. Its
middle arcs give \eqref{eq:flow}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
For round \(i\) fix an assignment \(z\) from Lemma~\ref{lem:assign}.
Each edge \(e\) used by \(J_i\) can exempt at most one selected cut
in \(\Dcal_i\) from restoration. Among the cuts that \(e\) crosses,
choose \(C\) with probability
\begin{equation}\label{eq:exempt}
                p_{Ce}=\frac{z_{Ce}+b_e}{x_e+b_e}.
\end{equation}
If \(x_e+b_e=0\), the edge is absent from the join with probability
one and we set \(p_{Ce}=0\). If \(b_e=0\) and \(x_e>0\), the
probabilities sum to at most one by \eqref{eq:flow}. When \(b_e>0\),
the edge is itself a selected deletion. It crosses only its own
selected cut, so at most one probability is specified in this round,
and \(z_{Ce}\le x_e\) makes it at most one. Any probability left
over exempts no cut.

For each cut \(C\in\Dcal_i\) crossed by \(e\) and not exempted by
that occurrence, add two copies of \(a_C\) to a multiset \(R_i\).
Set \(W_i=F_i\uplus J_i\uplus R_i\). Its odd-degree set is \(T\).
To check connectivity, take a deleted \(a_C\) absent from \(W_i\).
Some edge \(e\) of the join must cross \(C\), because \(C\) is
\(Q_i\)-odd. This occurrence exempted \(C\), so it restored every
other deleted edge on the path of \(e\) in \(S_i\). The path with
\(a_C\) removed, together with \(e\), connects the ends of \(a_C\).
This is the detour argument of Lemma~\ref{lem:connected}.

The numerator in \eqref{eq:exempt} cancels the extra capacity \(b_e\)
when we compute the expected restoration charge. For \(C\in\Dcal_i\),
\begin{align*}
 \EE[\ch^{R_i}_{a_C}]
 &=2\sum_{e\in C}\EE[\ch^{J_i}_e](1-p_{Ce})\\
 &\le \sum_{e\in C}(x_e+b_e)(1-p_{Ce})\\
 &=\sum_{e\in C}(x_e-z_{Ce})=d_C-1 .
\end{align*}
Zero-denominator terms vanish on both sides. Relative to the two
trees and two copies of \(x/2\), the net change on every deleted edge
is at most
\[
       \underbrace{-1}_{\text{deletion}}+
       \underbrace{(2-d_C)}_{\text{extra correction}}+
       \underbrace{(d_C-1)}_{\text{restoration}}=0 .
\]
Every other edge receives only the original tree multiplicity and
the base correction bound. Thus, coordinatewise,
\begin{equation}\label{eq:conditional}
       \EE[\ch^{W_0}+\ch^{W_1}\mid S_0,S_1]
                       \le \ch^{S_0}+\ch^{S_1}+x .
\end{equation}
Averaging over the pairs by \eqref{eq:dom} and choosing a round
uniformly gives \eqref{eq:main}.
\end{proof}

\subsection{Obtaining a pair for a specified cost vector}

For rational input and a fixed nonnegative cost vector, the proof
requires only one admissible pair with \(c(S_0)+c(S_1)\le2c^\top x\).
To see this, give an edge \(e\) with \(x_e+b_e>0\) the modified cost
\[
             c_e+2\sum_{\substack{C\in\Dcal_i\\e\in C}}
                        c_{a_C}(1-p_{Ce})
\]
in round \(i\), omitting the zero-capacity edges. This cost includes
all expected restorations conditional on using \(e\). Find a
minimum-cost \(Q_i\)-join. For each of its edges choose a least
costly exemption among the outcomes of positive probability, including
the option of no exemption when available. Each such choice preserves
the connectivity proof. The minimum join cost is at most the average
modified cost of the random join, and the deterministic exemptions
can only reduce the cost further. Hence the cheaper round costs at most
\(\bigl(c(S_0)+c(S_1)+c^\top x\bigr)/2\).

The main obstacle for a general fractional point is to find a suitable
pair in the first place. The next condition replaces the overlapping
constraints on narrow cuts by capacities on disjoint classes of edges.
Call the set of narrow cuts containing \(e\) its \emph{signature}.

\begin{corollary}\label{cor:signature}
Let \(\sigma(e)=\{C\in\Ncal(x):e\in C\}\). For each nonempty
signature \(L\) put \(m_L=x(\{e:\sigma(e)=L\})\). If
\begin{equation}\label{eq:signature}
              \sum_{L\ni C}\lceil 2m_L\rceil\le3
                         \qquad(C\in\Ncal(x)),
\end{equation}
then the hypotheses of Theorem~\ref{thm:pair} hold. For rational
\(x,c\), one can test \eqref{eq:signature} and, when it holds,
find a \(T\)-tour of cost at most \(3c^\top x/2\) in polynomial time.
\end{corollary}

\begin{proof}
The partition inequalities imply that \(x\) dominates a point \(p\)
of the spanning-tree polytope \cite[Sec.~50.5]{schrijver}. Make two
labeled copies of the ground set \(E\), one for each tree. The vector
\((p,p)\) belongs to the base polytope of the direct sum of the two
graphic matroids. On the same ground set use a partition matroid
with capacity \(\lceil2m_L\rceil\) across both copies of the class of
signature \(L\). Edges with empty signature are unrestricted. The
vector \((p,p)\) meets every capacity because \(p\le x\).

The common independent-set polytope is integral by matroid
intersection~\cite{schrijver}. Its face of cardinality \(2(|V|-1)\)
contains \((p,p)\) and has vertices representing pairs of spanning
trees. Condition~\eqref{eq:signature} makes every such pair
admissible. A decomposition of \((p,p)\) on that face gives
\eqref{eq:dom}. For a specified cost vector we can instead use
weighted matroid intersection to find a minimum-cost common
independent set of that size. Its cost is at most \(2c^\top p\le
2c^\top x\). The preceding construction then uses two maximum-flow
computations and two minimum-cost joins.

It remains to list the narrow cuts for the test. We give the details
because the test is applied before a tree pair is available. Fix a
root and take the shore of each narrow cut that avoids the root.
These shores form a laminar family \cite{cfg}. Indeed, suppose two
such shores \(A,B\) overlap and neither contains the other. They
are both \(T\)-odd. If \(A\cap B\) is \(T\)-even, so is \(A\cup B\).
By submodularity, the two corresponding cut values sum to at most
\(x(\delta(A))+x(\delta(B))<4\), contradicting \eqref{eq:lp}.
If \(A\cap B\) is \(T\)-odd, the two differences \(A\setminus B\)
and \(B\setminus A\) are \(T\)-even. The same contradiction follows
by applying submodularity to \(A\) and \(V\setminus B\).

There are only \(O(|V|)\) members of a laminar family of nonempty
subsets of \(V\). To enumerate them, order the nonroot vertices and
try each as the first vertex of the shore. Force earlier vertices
to the root side. Assign the remaining vertices successively to
either side, retaining a partial assignment only if an \(x\)-minimum
cut respecting the two forced sets has value below two. This test
is an ordinary minimum cut after contracting each forced set. Every
retained node extends to an output, and each output has a unique
search path of length at most \(|V|\). Hence \(O(|V|^2)\) minimum-cut
tests suffice.
\end{proof}

For half-integral \(x\), all numbers \(2m_L\) are integers and the
left side of \eqref{eq:signature} equals \(2x(C)\le3\). More generally,
individual edges may have arbitrary denominators if the total value
in each signature class is half-integral. Rounding the class totals
up separately can nevertheless rule out useful pairs, as the next
example shows.
\section{What tree pairs can and cannot certify}\label{sec:examples}

There are three distinct statements about a feasible point \(x\).
It may pass the signature test, it may admit a distribution of
admissible tree pairs satisfying \eqref{eq:dom}, or it may admit a
distribution of tours satisfying \eqref{eq:main}. Corollary~\ref{cor:signature}
and Theorem~\ref{thm:pair} give implications in this order. We give
an example for each failed converse. The first also shows that
the fractional argument reaches extreme points outside the scope
of half-integral rounding and convexity alone.

\subsection{A family of quarter-integral extreme points}

\begin{proposition}\label{prop:quarter}
There are two-vertex-connected graphs of arbitrarily large order, with
four terminals, for which \(P_T(G)\) has an extreme point \(x\)
with \(4x\) integral and \(2x\) nonintegral satisfying the hypotheses
of Theorem~\ref{thm:pair}. No support tree for these points crosses
every narrow cut exactly once.
\end{proposition}
\begin{proof}
Take \(G=K_{2,4}\) with hubs \(u,v\) and terminals \(T=\{a,b,c,d\}\).
We use \(au\) for the edge joining \(a\) and \(u\), and
\(\delta(uc)\) for \(\delta(\{u,c\})\). Figure~\ref{fig:quarter} specifies \(x\) and four spanning trees.
Each tree contains both edges at one terminal and one edge at each
other terminal. The average of their incidence vectors is \(x\).
In particular \(x(E)=5\) and the partition inequalities hold.

\begin{figure}[htbp]
\centering
\begin{minipage}[c]{.40\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
    hub/.style={circle,draw=ink,thick,inner sep=0pt,minimum size=6mm,fill=white},
    term/.style={circle,fill=ink,text=white,inner sep=0pt,minimum size=5.4mm}]
\node[hub] (u) at (-2.26,0) {$u$};
\node[hub] (v) at ( 2.26,0) {$v$};
\foreach \z/\h/\leftval/\rightval in {a/1.53/2/4,b/.51/1/3,c/-.51/3/1,d/-1.53/2/4}{
  \node[term] (\z) at (0,\h) {$\z$};
  \draw[thick] (u) -- node[pos=.60,fill=white,inner sep=1.3pt] {\(\leftval\)} (\z);
  \draw[thick] (\z) -- node[pos=.40,fill=white,inner sep=1.3pt] {\(\rightval\)} (v);
}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.57\linewidth}
\centering
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Tree & Edges & \(\delta(a)\) & \(\delta(d)\) & \(\delta(uc)\)\\
\midrule
\(S_0\)&\(au,av,bu,cu,dv\)&2&1&2\\
\(S_1\)&\(av,bv,cu,du,dv\)&1&2&1\\
\addlinespace
\(S_2\)&\(au,av,bv,cu,dv\)&2&1&1\\
\(S_3\)&\(av,bv,cv,du,dv\)&1&2&2\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{Edge labels give \(4x_e\). Filled vertices are terminals.
The last three columns count crossings. In each of these
columns, the first two entries sum to three, as do the last two. Each tree crosses
\(\delta(b)\) and \(\delta(c)\) once.}
\label{fig:quarter}
\end{figure}

\eqtitle{Narrow cuts and tree pairs}
If the hubs lie on the same side of a cut, its value is the sum
of the degrees of the terminals on the other side. These degrees
are \(3/2,1,1,3/2\), respectively. For a cut separating the hubs,
each terminal contributes one of its two incident edge values.
The minimum is
\(1/2+1/4+1/4+1/2=3/2\), attained only for the shore
\(\{u,c\}\) up to complementation. Changing the side of any
terminal increases this minimum by \(1/2\).
The narrow cuts are therefore the four terminal singletons and
\(\delta(\{u,c\})\), all \(T\)-odd. This proves feasibility.
The pairs \((S_0,S_1)\) and \((S_2,S_3)\) are admissible, and
choosing them with equal probability gives equality in \eqref{eq:dom}.
A tree crossing all four singleton cuts once would have only four
edges, since every edge meets exactly one terminal. A spanning tree
needs five.

\eqtitle{Why the point is extreme}
Let \(w\) satisfy the constraints tight at \(x\)
as equalities. The singleton partition gives \(w(E)=5\), and the
partitions merging just the endpoints of \(av\) or \(dv\) give
\(w_{av}=w_{dv}=1\). Write
\[
       (\alpha,\beta,\gamma,\eta)=(w_{au},w_{bu},w_{cu},w_{du}).
\]
The tight singleton cuts at \(b,c\) give
\(w_{bv}=1-\beta\) and \(w_{cv}=1-\gamma\).
The total and the tight cut at \(u\) give
\(\alpha+\eta=1\) and \(\beta+\gamma=1\).
Finally, the tight even cuts with shores \(\{u,a,c\}\) and
\(\{u,c,d\}\) give
\[
             2\beta+\eta=1,\qquad 2\beta+\alpha=1 .
\]
Hence \(\alpha=\eta=1/2,\ \beta=1/4,\ \gamma=3/4\).
These equalities uniquely determine \(w=x\).

\eqtitle{Extending the construction}
Replace \(av\) by a path with any number of new nonterminal vertices
and assign value one to every path edge. All four trees use \(av\),
so replacing it by the path in each tree preserves the averaging
identity. A cut crossing at least two path edges has value at least
two. Every other cut restricts to an original cut with the same
value, terminal parity and tree crossing counts. This proves feasibility
and admissibility. The singleton cuts at the original terminals still
force them to be leaves in a putative tree crossing every narrow cut
once. Removing these leaves would disconnect the two hubs.

For extremality, the singleton partition remains tight. On that face
each edge has value at most one by the partition merging its endpoints.
Thus any convex decomposition of the new point into feasible points
has all path entries equal to one in every term of positive weight.
Collapsing the path in each term gives a feasible point of the original
LP, since each original cut or partition lifts by putting all new
vertices on the side or in the part of \(a\). Extremality of the original point
forces every term to agree with it, and the path entries
are already fixed. The subdivided graph is two-vertex-connected since
it consists of four internally disjoint paths between \(u\) and \(v\).
\end{proof}

In particular, none of these extreme points dominates a convex
combination of half-integral feasible points. If such a combination
had mean \(z\le x\), then \(z(E)\ge |V|-1=x(E)\) would force
\(z=x\), contradicting extremality and the nonintegral entries of \(2x\).

\eqtitle{An instance with no half-integral optimum}
A strictly positive cost vector makes the point in
Figure~\ref{fig:quarter} the unique LP optimum. Sum the eight tight inequalities used in the
proof, with coefficient one on each. The resulting costs are
\[
\begin{array}{c|rrrrrrrr}
 e&au&av&bu&bv&cu&cv&du&dv\\\hline
 c_e&5&3&7&4&5&6&5&3 .
\end{array}
\]
The right-hand sides sum to \(5+4+4+1+1+2+2+2=21\). Equality in
the sum forces equality in all eight constraints, which uniquely
determines the point of Figure~\ref{fig:quarter}. Hence \(\LP=21\)
and Theorem~\ref{thm:main} alone gives no guarantee relative to
this optimum. Theorem~\ref{thm:pair} applies to it directly.

We can compute the tour optimum as well. Write \(k\) for the total
number of edge occurrences in a tour and \(w\) for its multiplicity
vector. Every edge meets exactly one terminal. Thus \(k\) is the sum
of four odd degrees, so connectivity implies \(k\ge6\). The three
partition terms in the cost sum to
\[
           3k-w_{av}-w_{dv}=2k+(k-w_{av}-w_{dv})\ge 2k+3 .
\]
Indeed, merging \(a,v,d\) into one part leaves four parts, with at
least three edges between them. The other five terms contribute
at least \(1+1+2+2+2=8\), giving a lower bound of \(23\).
The multiset \(\{au,av,av,bv,cu,dv\}\) is connected, has odd-degree
set \(T\), and costs \(23\). Thus \(\OPT=23\).

\eqtitle{Why the signature test fails}
The cut \(\delta(uc)\) contains exactly \(au,bu,cv,du\), with values
\(1/2,1/4,1/4,1/2\). These four edges have different signatures,
since they meet different terminal singleton cuts. Thus the four
ceilings in \eqref{eq:signature} sum to four. In
Figure~\ref{fig:quarter}, the first pair uses \(bu\) and omits \(cv\),
while the second pair uses \(cv\) and omits \(bu\). The pairs can
alternate these edges even though rounding the two capacities up
independently reserves space for both at once.

\subsection{A limitation of pairing}

A different issue arises under averaging. Two points can each admit
a suitable pair even though their midpoint admits no distribution
of suitable pairs. The narrow cuts used to test admissibility depend
on the point. The following example turns that dependence into an
obstruction on a single edge.

\begin{proposition}\label{prop:obstruction}
There is an \(x\in P_T(G)\) with all narrow cuts of value at most
\(3/2\) that satisfies the conclusion of Theorem~\ref{thm:pair}
but fails its hypotheses.
\end{proposition}
\begin{proof}
Let \(V=\{0,\ldots,6\}\), \(T=\{0,1,2,3\}\), and use the edges
in the table. For an edge \(ij\) write \(x_{ij}\) for its weight. Inside
\(\delta(\cdot)\), a string lists the vertices of a shore.
Here \(x=(p+q)/2\).
\[
\begin{array}{c|rrrrrrrrr}
e&04&06&13&15&23&25&26&34&45\\\hline
4x_e&3&5&1&3&2&3&3&3&2\\
2p_e&2&2&0&2&1&1&2&1&1\\
2q_e&1&3&1&1&1&2&1&2&1
\end{array}
\]
The vector \(2p\) is the sum of the incidence vectors of the trees
\(\{04,06,15,23,25,26\}\) and \(\{04,06,15,26,34,45\}\).
The vector \(2q\) dominates the sum for the trees
\(\{04,06,13,23,25,34\}\) and \(\{06,15,25,26,34,45\}\).
This verifies the partition inequalities. For completeness, fix the
shore omitting vertex \(0\), let \(A\) be its intersection with \(T\),
and minimize the cut value over the eight subsets of \(456\) added
to \(A\), excluding the empty shore. Summing the crossing columns above
gives the following minima.
\[
\begin{array}{c|rrrrrrrr}
 A&\varnothing&12&13&23&1&2&3&123\\\hline
 2p&4&4&4&4&2&4&2&4\\
 2q&4&4&4&4&2&4&4&2\\
 4x&8&8&8&10&4&8&6&6
\end{array}
\]
In the \(4x\) row the only shores with value below eight are
\(1,15,3,12345\), with values \(4,6,6,6\). In particular \(p,q\)
are feasible half-integral points, so mixing their tour distributions
from Theorem~\ref{thm:main} proves \eqref{eq:main} for \(x\).

\eqtitle{Why every pair overuses edge \(15\)}
For any admissible pair let \(m\) be its combined incidence vector.
Take the six-part partition \(\Pcal\) merging only \(0,6\).
Each tree contributes at least five crossings. Compare this partition
with the three narrow cuts at \(3,15,06\), where \(06\) is the
complement of \(12345\). Summing their incidences counts edge \(13\)
twice and misses \(15\). Every other coefficient agrees with the partition, so
\begin{align*}
 10\le m(\delta(\Pcal))
   &=m(\delta(3))+m(\delta(15))+m(\delta(06))+m_{15}-m_{13}\\
   &\le 9+m_{15}-m_{13}.
\end{align*}
The last inequality uses admissibility on the three indicated narrow
cuts. Both trees cross \(\delta(1)\), so \(m_{15}+m_{13}\ge2\).
Together these bounds imply \(2m_{15}\ge3\), whence \(m_{15}\ge2\)
by integrality. But \(2x_{15}=3/2\), precluding \eqref{eq:dom}.
\end{proof}

\section{Further questions}\label{sec:outlook}

For a feasible point \(x\), call the existence of a distribution as
in Theorem~\ref{thm:pair} the pair condition. The last example shows
that this condition can fail even when each narrow cut has value
at most \(3/2\). It also suggests why extreme points deserve separate
attention. Tour distributions can always be mixed under convex
combinations of their bounds. Mixing the tree pairs for
\(p\) and \(q\) in Proposition~\ref{prop:obstruction} cannot certify
the midpoint because of the lower bound on the use of \(15\).

One question is whether the pair condition holds for every extreme
point all of whose narrow cuts have value at most \(3/2\). On the
spanning-tree face \(x(E)=|V|-1\), the inequality in \eqref{eq:dom}
must be equality on every edge, by summing over \(E\). In particular,
every narrow cut of value \(3/2\) must be crossed exactly three times
by every pair of positive probability. More generally, a narrow cut
of value \(d\) on this face must be active with probability \(2d-2\),
since the only combined crossing counts are two and three. This
reduces the question on that face to realizing prescribed frequencies
of simultaneous single and double crossings.

A second question concerns points with a narrow cut of value greater
than \(3/2\). On the same face, the preceding count rules out
any distribution satisfying both \eqref{eq:admiss} and \eqref{eq:dom}. A proof for such points would have
to accommodate other crossing profiles or use a different
decomposition.  Lemma~\ref{lem:assign} requires only the partition inequalities
and a collection of fundamental cuts from one tree. The open issue
is how to arrange the deletions so that both rounds can pay for
their corrections on those cuts.

\section*{Verification and use of software}

A separate Lean~4 development formalizes the distributional
inequality \eqref{eq:main} for half-integral points. The proof takes
the Nash-Williams--Tutte packing theorem and the Edmonds--Johnson
join dominant theorem as explicit hypotheses. The declaration
\texttt{PairedTours.Graph.original\_bound} produces a nonempty list
\(\mathcal W\) of tours, allowing repetitions. With \(d_e=2x_e\),
it proves
\[
        4\sum_{W\in\mathcal W}\ch^W_e\le3|\mathcal W|d_e
                         \qquad(e\in E).
\]
Uniform sampling from the list gives \eqref{eq:main}. The cycle
development verifies the case \(h=2\) of
Proposition~\ref{prop:sharp} with integer scaling for rational LP
vectors. The refined packing bound, the running-time analysis, the
general arc lengths and the fractional results are proved in the
text.

The eight Lean modules compiled with Lean~4.33.1 and passed kernel
replay. Separate Node.js scripts checked the finite examples and
enumerated small pairs of spanning trees. OpenAI Codex
assisted in developing the arguments, searching for examples,
preparing the verification code and drafting the manuscript.


\begin{thebibliography}{10}
\small
\setlength{\itemsep}{.25em}
\bibitem{cfg}
J.~Cheriyan, Z.~Friggstad, and Z.~Gao.
Approximating minimum-cost connected \(T\)-joins.
\emph{Algorithmica} 72 (2015), 126--147.
\ddoi{10.1007/s00453-013-9850-8}.

\bibitem{ej}
J.~Edmonds and E.~L.~Johnson.
Matching, Euler tours and the Chinese postman.
\emph{Mathematical Programming} 5 (1973), 88--124.
\ddoi{10.1007/BF01580113}.

\bibitem{gao}
Z.~Gao.
On the metric \(s\)-\(t\) path traveling salesman problem.
\emph{SIAM Journal on Discrete Mathematics} 29 (2015), 1133--1149.
\ddoi{10.1137/14096712X}.

\bibitem{gottschalk}
C.~Gottschalk.
\emph{Algorithms and Complexity Results for Submodular Function
Maximization, Traveling Salesman and Other Graph Design Problems}.
Ph.D. thesis, RWTH Aachen University, 2017.
\ddoi{10.18154/RWTH-2017-00905}.

\bibitem{gv}
C.~Gottschalk and J.~Vygen.
Better \(s\)-\(t\)-tours by Gao trees.
\emph{Mathematical Programming} 172 (2018), 191--207.
\ddoi{10.1007/s10107-017-1202-z}.

\bibitem{li}
H.~Li.
The integrality gap for Path TSP is \(3/2\).
Preprint, 2026.
\href{https://arxiv.org/abs/2612.22861}{arXiv:2612.22861}.

\bibitem{nw}
C.~St.~J.~A.~Nash-Williams.
Edge-disjoint spanning trees of finite graphs.
\emph{Journal of the London Mathematical Society} 36 (1961), 445--450.
\ddoi{10.1112/jlms/s1-36.1.445}.

\bibitem{schrijver}
A.~Schrijver.
\emph{Combinatorial Optimization: Polyhedra and Efficiency}.
Algorithms and Combinatorics 24, Springer, Berlin, 2003.

\bibitem{sebo}
A.~Seb\H{o}.
Eight-fifth approximation for the path TSP.
In \emph{Integer Programming and Combinatorial Optimization (IPCO 2013)},
Lecture Notes in Computer Science 7801, Springer, 2013, 362--374.

\bibitem{svz}
A.~Seb\H{o} and A.~van Zuylen.
The salesman's improved paths through forests.
\emph{Journal of the ACM} 66 (2019), Article 28.
\ddoi{10.1145/3326123}.

\bibitem{sv}
A.~Seb\H{o} and J.~Vygen.
Shorter tours by nicer ears: \(7/5\)-approximation for the graph-TSP,
\(3/2\) for the path version, and \(4/3\) for two-edge-connected subgraphs.
\emph{Combinatorica} 34 (2014), 597--629.
\ddoi{10.1007/s00493-014-2960-3}.

\bibitem{traub}
V.~Traub.
Improving on Best-of-Many-Christofides for \(T\)-tours.
\emph{Operations Research Letters} 48 (2020), 798--804.
\ddoi{10.1016/j.orl.2020.09.009}.

\bibitem{tutte}
W.~T.~Tutte.
On the problem of decomposing a graph into \(n\) connected factors.
\emph{Journal of the London Mathematical Society} 36 (1961), 221--230.
\ddoi{10.1112/jlms/s1-36.1.221}.
\end{thebibliography}
\end{document}